\documentclass[10pt,twocolumn]{article}
\usepackage[letterpaper,margin=0.72in,columnsep=0.25in]{geometry}
\usepackage[T1]{fontenc}
\usepackage{amsmath,amsthm,booktabs,array,tabularx,graphicx}
\IfFileExists{newtxtext.sty}{\usepackage{newtxtext,newtxmath}}{\usepackage{txfonts}}
\usepackage{microtype}
\usepackage{xcolor}
\usepackage[font=small,labelfont=bf]{caption}
\usepackage[numbers,sort&compress]{natbib}
\usepackage[colorlinks=true,linkcolor=blue!45!black,citecolor=blue!45!black,urlcolor=blue!45!black]{hyperref}
\usepackage{cleveref}
\hypersetup{pdftitle={Strict locality and thermal reversibility for free fermions},pdfauthor={Mark Gladden},pdfsubject={Strict fermionic support, thermal reversibility and noise optimization}}
\graphicspath{{figures/}}
\newtheorem{theorem}{Theorem}

\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{remark}
\DeclareMathOperator{\Tr}{Tr}
\DeclareMathOperator{\tr}{tr}
\DeclareMathOperator{\spec}{spec}

\DeclareMathOperator{\ad}{ad}

\newcommand{\C}{\mathbb C}
\newcommand{\R}{\mathbb R}
\newcommand{\Z}{\mathbb Z}
\newcommand{\one}{\mathbf 1}
\newcommand{\ii}{\mathrm i}
\newcommand{\cL}{\mathcal L}
\newcommand{\cS}{\mathcal S}
\newcommand{\cD}{\mathcal D}

\newcommand{\NL}{\mathrm{NL}}
\newcommand{\lin}{\mathrm{lin}}
\newcommand{\norm}[1]{\left\lVert#1\right\rVert}
\newcommand{\abs}[1]{\left|#1\right|}

\newcommand{\ip}[2]{\langle #1,#2\rangle}
\newcommand{\dd}{\,\mathrm d}

\newcommand{\vct}[1]{|#1\rangle\!\rangle}
\title{Strict locality and thermal reversibility\\for free fermions}
\author{Mark Gladden\\\small EQP AI, independent research laboratory\\\small\href{https://eqp.ai}{eqp.ai}}
\date{5 November 2026}
\begin{document}
\twocolumn[\maketitle
\begin{abstract}
Can a free-fermion Gibbs state admit reversible dissipation whose jumps have exactly bounded spatial support? We study finite fermion rings on their full Fock spaces, allowing complex, inhomogeneous and nonlinear jumps in local CAR algebras. For a fixed finite-range, number-conserving band Hamiltonian at positive finite inverse temperature, primitive KMS-symmetric baths with support bounded independently of ring size exist along an unbounded sequence of sizes precisely when every band is flat. For adjacent-pair noise in the hopping chain, we then determine a normalized projected-noise defect: its linear optimum is a constrained weighted median, and nonlinear noise cannot improve it on six sites or on any even ring of at least 512 sites, at every finite nonzero inverse temperature. Positive penalties control the nonlinear mass of near optimizers, and the large-even-ring value has high-temperature coefficient $1/(3\pi)$. Finally, enlarging support produces actual primitive Gibbs baths on six sites: three sites are necessary and sufficient on an explicit temperature interval, exactly four are needed at $t=\log16$, and four suffice at every finite $t>0$. The projected-noise optimization is not stationary-state-error optimization and supplies no mixing-time bound. The proofs combine analytic arguments with exact finite certificates; the supplied Lean coverage is explicitly partial.
\end{abstract}
\vspace{0.7em}]
\section{Introduction}\label{sec:introduction}
A free-fermion target does not require a free-fermion bath. A local jump can contain any polynomial in the creation and annihilation operators on its support. The question is whether allowing that larger noise class changes the compatibility of locality with thermal reversibility. We impose \emph{exact support on each jump}: an arbitrarily small spatial tail is outside the admissible class, not a small perturbation within it.

Three questions organize the paper. First, which finite-range band Hamiltonians permit a primitive reversible bath with a support bound independent of the ring size? Second, when adjacent-pair support prevents exact reversibility, what is the least noise asymmetry per unit noise intensity, and can nonlinear jumps improve it? Third, how far must support be enlarged to obtain actual primitive Gibbs baths? The answers are, respectively, an all-flat-band criterion, a sharp linear optimum with nonlinear rigidity in specified domains, and a three-/four-site support comparison on six sites. Table~\ref{tab:results} separates their quantifiers.

The common mechanism is the spreading of a supported operator under thermal conjugation, together with positivity of the \emph{complete} noise covariance. Forbidden covariance diagonals are sums of squares, so different jumps cannot cancel their unwanted components. The quantitative problem needs more than this support test: globally bounded dual witnesses must control every local input, including mixed Clifford grades. The positive constructions face a different constraint: a covariance that is positive at the ring momenta need not have the required short spatial factors.

\begin{table*}[t]
\centering\small
\caption{Results at a glance. All support bounds apply to each individual jump in the CAR algebra. A positive projected-noise optimum is not a stationary-state-error bound.}
\label{tab:results}
\begin{tabularx}{\textwidth}{@{}p{0.19\textwidth}p{0.25\textwidth}X@{}}
\toprule
Question & Target and domain & Conclusion \\
\midrule
Strict reversible support (Theorem~\ref{thm:flat}) & Fixed band symbol and $\beta>0$; fixed cell support; sufficiently large rings & Every centered jump uses flat modes. A primitive bounded-support bath exists along unbounded sizes exactly in the all-flat case. \\
Sharp linear cost (Theorem~\ref{thm:linear}) & Hopping target; adjacent pairs; even $N\ge4$; $t>0$ & The constrained weighted median gives $g_N(t)$ and an explicit attaining family. \\
Nonlinear rigidity (Theorem~\ref{thm:nonlinear}) & Same target and support; $N=6$ or even $N\ge512$; $t>0$ & The full optimum remains $g_N(t)$; positive penalties control nonlinear noise. Smaller certified domains are in Appendix~\ref{app:extensions}. \\
Exact Gibbs baths (Theorem~\ref{thm:support}) & Six-site hopping target; three or four consecutive sites & The minimum is three on $0<t\le t_*$ and four at $t=\log16$; four suffice for every finite $t>0$. The complete nonlinear three-site threshold is open. \\
\bottomrule
\end{tabularx}
\end{table*}

\paragraph{Relation to earlier work.}
KMS symmetry has an established structural theory. Fagnola and Umanit\`a characterize the noise-space transformation and the one-sided condition in Theorem~18 of Ref.~\cite{fagnola2010}; Ding, Li and Lin give a trace-centered decomposition and coherent completion in Lemma~9 and Theorem~10 of Ref.~\cite{ding2025}. We use that theory rather than propose a new characterization of detailed balance. Reversible fermionic dynamics also predates the present strict-support question~\cite{stragier1984}.

Exact KMS samplers for noncommuting Hamiltonians can instead use spatially decaying tails. Chen, Kastoryano and Gily\'en construct such samplers~\cite{chen2023}; the related thermal-simulation construction explicitly distinguishes quasi-locality from the loss of exact balance that truncation may cause~\cite{chen2025}. For fermions, \v{S}m\'id, Meister, Berta and Bondesan define fermionic support and establish quasi-locality of their filtered construction~\cite[Section~II~D]{smid2025}. These positive results concern a different admissible class, not exceptions to a hard-support obstruction.

The closest Fourier-space comparison is Zhang and Barthel's rational-covariance analysis for finite-range quasifree and quadratic systems~\cite{zhang2022}; their companion treatment carefully distinguishes these dynamical classes~\cite{barthel2022}. Our flat-band argument instead transports every local Clifford grade and permits inhomogeneous nonlinear jumps. Goldstein's finite-range obstruction for preparation of pure topological states~\cite{goldstein2019} is a useful related comparison, but its target, dimensional and relaxation-rate hypotheses differ from the finite-temperature KMS problem here. For positive constructions we use the commuting gain/loss mechanism of Firanko, Goldstein and Arad~\cite[Claim~4.2]{firanko2024}; the question addressed here is the support of its factors. Tupkary, Dhar, Kulkarni and Purkayastha likewise study how bath support affects thermalization feasibility, with different conservation, weak-coupling and optimization requirements~\cite{tupkary2024}.

Section~\ref{sec:model} fixes the support and balance conventions and defines the objective. Sections~\ref{sec:obstruction}--\ref{sec:support} give the three results. Section~\ref{sec:discussion} explains their operational boundaries, including an exact example in which improving the noise objective worsens stationary-state accuracy. Proof appendices separate analytic arguments, finite certificates and the accepted partial formalization.

\section{Support, balance and the noise objective}\label{sec:model}
We work on the full $2^N$-dimensional Fock space of $N$ complex fermions, with $\{c_j,c_k^\dagger\}=\delta_{jk}\one$ and $\{c_j,c_k\}=0$. Here CAR denotes these canonical anticommutation relations. A jump has support at most $\ell$ if it belongs to the CAR algebra of some $\ell$ consecutive cyclic sites. This is fermionic support, not spin support after a Jordan--Wigner transformation. Odd jumps are allowed. No fixed-particle-number or fixed-parity restriction is imposed. ``Local'' refers to the jumps, not to tensor-product locality of the generator on every observable. For example, if $L$ and $X$ are odd and have disjoint fermionic supports, then the dissipator in~\eqref{eq:gkls} acts as $\cD_L(X)=-2XL^\dagger L$, whereas it vanishes on an even $X$ with disjoint support. Mixed-parity competitors are therefore an enlarged mathematical class; our positive constructions use parity-homogeneous jumps. None of the full-algebra balance statements is silently replaced by balance only on even observables~\cite[Section~II~C]{smid2025}.

A finite jump family defines the Heisenberg generator
\begin{equation}\label{eq:gkls}
\cL(X)=\ii[G,X]+\sum_a\left(L_a^\dagger XL_a-\tfrac12\{L_a^\dagger L_a,X\}\right),
\end{equation}
where $G$ is an arbitrary Hermitian matrix unless a construction specifies otherwise. Neither $G$ nor the number or size of the rates has a common bound across competitors. For a faithful target $\rho=e^{-B}/\Tr e^{-B}$, define
\begin{equation}\label{eq:kms}
\begin{split}
\ip{X}{Y}_\rho&=\Tr(\rho^{1/2}X^\dagger\rho^{1/2}Y),\\
\Gamma_\rho(X)&=\rho^{1/2}X\rho^{1/2},\qquad
\cL^\sharp=\Gamma_\rho^{-1}\cL_*\Gamma_\rho.
\end{split}
\end{equation}
\emph{Strict KMS symmetry} means $\cL=\cL^\sharp$. This fixes the balance convention; it is not just stationarity and is not a detailed-balance condition only modulo an arbitrary Hamiltonian commutator. A strictly KMS-symmetric Markov generator has stationary state $\rho$. We call a bath primitive when its semigroup converges to a unique faithful stationary state.

Put $d=2^N$, $\tr_d=d^{-1}\Tr$ and $L_a^\circ=L_a-\tr_d(L_a)\one$. Scalar centering changes only the coherent presentation of~\eqref{eq:gkls}. The canonical centered noise intensity is
\begin{equation}\label{eq:intensity}
D=\sum_a\tr_d((L_a^\circ)^\dagger L_a^\circ).
\end{equation}
It is not a rate gap, a coherent budget or the norm of the full generator. Normalize vectorization by $\vct{X}=\operatorname{vec}(X)/\sqrt d$, let $Q=I-\vct{\one}\langle\!\langle\one|$, and use the normalized Choi convention in which $X\mapsto LXL^\dagger$ has Choi matrix $\vct{L}\langle\!\langle L|$. Our objective is
\begin{equation}\label{eq:eta}
\eta_B(\cL)=\norm{Q\,C((\cL-\cL^\sharp)_*)\,Q}_1.
\end{equation}
The subscript 1 denotes the conventional Schatten trace norm, with no extra dimension factor. We optimize $\eta_B/D$ for $D>0$, equivalently $\eta_B$ at $D=1$: scaling all jumps by $\sqrt\kappa$ multiplies both quantities by $\kappa$. This normalization fixes total noise intensity, not intensity per site. The ratio is not a probability and need not be at most one.

Choose an orthonormal Hermitian Clifford basis for $\tr_d$. Write $\ell_a$ for the coefficient column of $L_a^\circ$ and $\mathsf G=\sum_a\ell_a\ell_a^\dagger$. If $T\overline\ell$ represents the modular adjoint
\begin{equation}\label{eq:theta}
\Theta_B(L)=e^{-B/2}L^\dagger e^{B/2},
\end{equation}
then the complete, global coefficient-space identity is
\begin{equation}\label{eq:gram}
\eta_B=\norm{\mathsf G-T\overline{\mathsf G}T^\dagger}_1,
\qquad D=\Tr\mathsf G.
\end{equation}
The noise covariance $\mathsf G$ is distinct from the coherent operator $G$. The bar denotes entrywise complex conjugation; $\Theta_B$ is antilinear, while $T$ is its linear coefficient matrix. Both sides include the entire modular image, including its nonlocal tails. One-sided multiplication terms vanish under the two Choi projections; hence $G$ does not affect~\eqref{eq:eta}. Appendix~\ref{app:gram} proves the identity and its dual form.

This elimination of coherent terms is also a limitation. For a trial generator that does not preserve $\rho$,
\begin{equation}\label{eq:nonunital}
\cL^\sharp(\one)=\rho^{-1/2}\cL_*(\rho)\rho^{-1/2}
\end{equation}
need not vanish. We use an \emph{algebraic} KMS adjoint, not necessarily a reversed unital Markov semigroup. Strict symmetry implies $\eta_B=0$, but $\eta_B=0$ alone does not impose the missing one-sided condition. Although $\eta_B\le\norm{(\cL-\cL^\sharp)_*}_\diamond$, optimizing~\eqref{eq:eta} does not optimize that diamond norm, stationary-state error or mixing time.

There is a useful distinction between a \emph{specified generator} and an \emph{existence problem}. If its centered noise has $\eta_B=0$, the known KMS completion constructs a suitable Hermitian $G$ with the same jumps~\cite[Lemma~9 and Theorem~10]{ding2025}. This does not assert symmetry for an arbitrary preassigned $G$, locality of that completion, or primitivity. Appendix~\ref{app:gram} gives the one-sided equation explicitly.

For the quantitative results, fix the zero-chemical-potential hopping target
\begin{equation}\label{eq:hopping}
H_0=-\sum_{j\in\Z/N\Z}(c_j^\dagger c_{j+1}+c_{j+1}^\dagger c_j),
\quad B=\tau H_0.
\end{equation}
Set $t=|\tau|=|\beta J_{\rm hop}|$; $t$ is a dimensionless inverse temperature, not evolution time. On even rings a staggered change $c_j\mapsto(-1)^jc_j$ reverses $\tau$ without changing support. All displayed hopping constructions below use $\tau=t>0$; for $\tau<0$ apply this staggered transformation to the displayed jumps and coherent term. For adjacent-pair jumps only Clifford degrees $1,2,3,4$ occur after centering. Let
\begin{equation}\label{eq:mass}
D_m=\sum_a\norm{P_m\ell_a}_2^2,
\qquad D_{\NL}=D_2+D_3+D_4.
\end{equation}
Here $P_m$ is the orthogonal projection onto Clifford grade $m$, defined in Appendix~\ref{app:gram}. Linear centered noise is the span of the $c_j,c_j^\dagger$ (grade one); ``nonlinear'' means positive mass in grades two through four. These are tracial Clifford grades, not vacuum-normal polynomial degrees. Arbitrary cross-grade coherences remain allowed.

\section{The strict-support obstruction}\label{sec:obstruction}
Before quantifying the hopping example, consider a fixed one-dimensional band Hamiltonian with $q$ orbitals per cell,
\begin{equation}\label{eq:symbol}
h(z)=\sum_{a=-r}^{r}h_a z^a,\qquad h_{-a}=h_a^\dagger,
\qquad H_N=\mathrm d\Gamma(h_N),
\end{equation}
where $h_N$ is its periodic $N$-cell realization. In this section $N$ counts cells, so the full Fock dimension is $2^{qN}$ and support is measured in cells rather than single orbitals. Fix $\beta>0$ and an interval length $R$, independently of $N$. A flat band is an eigenvalue branch of $h(z)$ that is constant; let $F$ be the set of its distinct energies.

\begin{theorem}[Flat-band criterion]\label{thm:flat}
For all sufficiently large $N$, every centered jump of a strictly KMS-symmetric generator for $e^{-\beta H_N}/Z_N$, individually supported on at most $R$ cells, belongs to the CAR algebra of the one-particle subspace
\[
\mathcal H_{F,N}=\bigoplus_{e\in F}\ker(h_N-eI).
\]
This holds for arbitrary complex, inhomogeneous and nonlinear finite jump families, with no lower bound on their nonzero amplitudes. If $F$ is empty, all centered noise vanishes. If a dispersive band is present, such generators, also after adding $\ii[H_N,\cdot]$, are nonprimitive for all sufficiently large $N$.

Conversely, if every band is flat, primitive KMS-symmetric baths exist with one fixed support bound for arbitrarily large rings. Thus existence of some uniformly bounded-support primitive KMS bath on an unbounded sequence of ring sizes is equivalent to all bands being flat.
\end{theorem}

The existence statement does not assert feasibility for \emph{every} prescribed $R$. The size threshold in the obstruction is not effective. Finite exceptional rings, spatial tails, stationarity without KMS symmetry, and an even-observable-only balance condition are not covered.

\paragraph{Why strict support is restrictive.}
The mechanism is positivity, not an assumption of termwise detailed balance. Let $\mathcal V_R$ be the span of all Clifford monomials supported on intervals of length $R$. A forbidden coefficient $f\perp\mathcal V_R$ has zero forward Gram diagonal. KMS symmetry and~\eqref{eq:gram} give
\begin{equation}\label{eq:positive-tail}
0=\sum_a\abs{\ip{f}{\Theta(L_a^\circ)}}^2.
\end{equation}
Every reversed jump therefore lies in $\mathcal V_R$. The reverse need not remain in the \emph{same} interval, or in any one interval; confusing these statements would make the hypothesis stronger than justified. For grade one this support test alone gives no obstruction: $V_R$ already contains every one-site field. The linear part consequently needs the separate positive-covariance argument in Appendix~\ref{app:flat}.

In grade one, however, every row fits in an allowed interval, so this forbidden-row test alone is empty. The linear step instead uses the finite-range covariance identity and positivity on each dispersive spectral branch. For a quadratic target, thermal conjugation is exterior transport in each Clifford grade. A finitely supported input gives Laurent-polynomial coefficients. After projecting onto algebraic band branches, a dispersive leg introduces an exponential of a nonconstant algebraic energy. Such an exponential cannot be algebraic. For nonlinear grades, this argument is made on generic total-momentum fibers, before any possible cancellation between bands. Positivity is used separately for the linear covariance block. Appendix~\ref{app:flat} gives the finite-ring transfer, including the common exact flat kernel and the extension through band crossings. These steps exclude arbitrarily weak dispersive noise; a limiting argument about normalized baths alone would not suffice.

For the converse, if $F=\{e_1,\ldots,e_f\}$ contains all energies, then
\begin{equation}\label{eq:flat-interpolation}
e^{\pm\beta h/4}
=\sum_{e\in F} e^{\pm\beta e/4}
 \prod_{e'\ne e}\frac{h-e'I}{e-e'}.
\end{equation}
Use the antilinear annihilator $c(v)=\sum_i\overline{v_i}c_i$, with $c^\dagger(v)=c(v)^\dagger$. Take loss jumps $c(e^{\beta h/4}e_\mu)$ and gain jumps $c^\dagger(e^{-\beta h/4}e_\mu)$ for each site-orbital basis vector $e_\mu$. The modular adjoint sends $c(v)$ to $c^\dagger(e^{-\beta h/2}v)$, pairing the two jumps also for complex $h$. Each has support at most $2r(f-1)+1$ cells. Their commuting positive rate matrices have the thermal ratio in every energy mode. They span all annihilation and creation fields, so the resulting bath is primitive. This uses the standard Gaussian detailed-balance mechanism of Ref.~\cite{firanko2024}; the role of flatness is the exact polynomial identity~\eqref{eq:flat-interpolation}.

\section{Sharp adjacent-pair noise bounds}\label{sec:optimum}
Return to~\eqref{eq:hopping}. After symmetry averaging, two-site linear gain and loss have an affine energy bias $s\lambda$. Thermal reversibility instead requires the curved bias $\tanh(t\lambda/2)$. Their weighted mismatch is the source of the optimization below; it is not a fit to a state-distance objective. For even $N\ge4$, let $\lambda=2\cos(2\pi k/N)$ run over the distinct positive adjacency energies, with multiplicity $m_\lambda$. Define
\begin{equation}\label{eq:median}
\begin{split}
g_N(t)&=\frac2N\min_{0\le s\le1/2}
 \sum_{\lambda>0}w_\lambda(t)\abs{s-r_\lambda(t)},\\
r_\lambda(t)&=\frac{\tanh(t\lambda/2)}{\lambda},\quad
w_\lambda(t)=m_\lambda\lambda[1+\cosh(t\lambda)].
\end{split}
\end{equation}
A weighted median is a value with at most half the total weight strictly on either side. Thus $s$ is a weighted median of the required slopes $r_\lambda$, clipped to the physical interval $[0,1/2]$. In particular, the constraint is not optional when a formal unconstrained optimum would give negative local jump rates.

\begin{theorem}[Linear optimum and attaining bath]\label{thm:linear}
For every even $N\ge4$ and $t>0$, $g_N(t)$ is the minimum of $\eta/D$ over all nonzero adjacent-pair linear noise, including inhomogeneous complex competitors. If $s$ minimizes~\eqref{eq:median} and $a=1/(2N)$, it is attained with $D=1$ by
\begin{equation}\label{eq:pair-jumps}
\begin{split}
L^+_{j,\sigma}&=\sqrt{\frac{a(1+2\sigma s)}2}\,
(c_j^\dagger+\sigma c_{j+1}^\dagger),\\
L^-_{j,\sigma}&=\sqrt{\frac{a(1-2\sigma s)}2}\,
(c_j+\sigma c_{j+1}),\qquad \sigma\in\{-1,1\}.
\end{split}
\end{equation}
Zero-rate members may be omitted. For $N\ge6$, $g_N(t)>0$; $g_4(t)=0$.
\end{theorem}

On six sites the positive energies are $1$ (multiplicity two) and $2$ (multiplicity one). The energy-two weight is larger for $t>0$, so the median is $s=\tanh(t)/2$; substituting it gives~\eqref{eq:six-value}. At other sizes the constraint can be active, as Figure~\ref{fig:median} illustrates.

\begin{figure}[tb]
\centering
\includegraphics[width=\linewidth]{weighted_median.pdf}
\caption{Why the slope constraint matters. The linear objective~\eqref{eq:median} at $N=10$, $t=3/2$ is minimized over physical adjacent-pair noise at $s=1/2$. The dashed extension is algebraic only: beyond this boundary some displayed local rates are negative. Its lower unconstrained minimum is not an admissible bath. The curve is an illustration of Theorem~\ref{thm:linear}, not a new nonlinear certificate.}
\label{fig:median}
\end{figure}

Averaging a competitor's positive covariance over symmetries reduces the linear problem to two affine Fourier symbols. Such averaging is a proof operation, not a symmetry assumption on the original bath. A matching degree-one dual certificate bounds every original patch directly. Appendix~\ref{app:linear} gives both arguments and the normalization of~\eqref{eq:pair-jumps}.

\begin{theorem}[Nonlinear optimum and rigidity]\label{thm:nonlinear}
For arbitrary adjacent-pair noise in the full class of Section~\ref{sec:model}, the following bounds hold at every finite $t>0$.

For $N=6$, put $v=e^t$ and
\begin{equation}\label{eq:six-value}
g_6(t)=\frac{(v-1)^3(v+1)}{6v(v^2+1)}.
\end{equation}
With $P(v)=v^6+v^5+v^4+6v^3+v^2+v+1$, set
\begin{equation}\label{eq:six-gap}
\Delta_6(t)=\frac{(v-1)^9(v+1)(v^2+3v+1)}
 {36v^2(v^2+1)P(v)}.
\end{equation}
Then $\eta\ge g_6(t)D+\Delta_6(t)D_{\NL}$.

For every even $N\ge512$,
\begin{equation}\label{eq:large-gap}
\eta\ge g_N(t)D+\delta(t)D_{\NL},\qquad
\delta(t)=\min\{t^3/16384,49/256\}.
\end{equation}
In both domains the full nonlinear minimum is $g_N(t)$, attained by~\eqref{eq:pair-jumps}. Every exact optimizer has centered linear noise. More generally, if $D>0$ and $\eta/D\le g_N(t)+\varepsilon$, then
\begin{equation}\label{eq:near-optimal}
\frac{D_{\NL}}D\le
\begin{cases}
\varepsilon/\Delta_6(t),&N=6,\\
\varepsilon/\delta(t),&N\ge512\text{ even}.
\end{cases}
\end{equation}
\end{theorem}

The result restricts the canonical noise, not $G$: an optimizing generator may still contain an interacting coherent term. Nor does it identify a unique linear optimizer. At high temperature,
\[
g_6(t)=t^3/6+O(t^5),\qquad
\Delta_6(t)=5t^9/432+O(t^{11}).
\]
The second expression is the certified penalty, not the optimum in a nonlinear-only class. It makes~\eqref{eq:near-optimal} weak near $t=0$ at fixed error tolerance.

The distinct scales are illustrated in Appendix~\ref{app:six}, Figure~\ref{fig:six-coefficients}.

The proof pinches the complete Gram defect onto Clifford grades. For six sites, exact spectral witnesses handle grades one and two, and full forbidden-tail Grams handle grades three and four. For large rings, three compatible estimates cover the temperature axis:
\begingroup\setlength{\arraycolsep}{4pt}
\begin{equation}\label{eq:regime-penalties}
\begin{array}{c|c|c}
\text{domain}&\text{size condition}&\text{nonlinear penalty}\\\hline
0<t\le1/2&N\ge38\text{ even}&t^3/1024\\
1/2\le t\le5/2&N\ge512\text{ even}&t^3/16384\\
t\ge5/2&N\ge6& (17t/40-1)(17t/40+2)
\end{array}
\end{equation}
\endgroup
The last row compares with the \emph{actual} linear optimum for odd $N$, not formula~\eqref{eq:median}. The hot and middle estimates are computer-assisted analytic inequalities with outward-rational bounds over complete intervals, not interpolation between tested temperatures. The cold estimate follows from local heat compression and a finite exact walk certificate. Appendices~\ref{app:six} and~\ref{app:uniform} specify the proofs and certificate objects. The number 512 is a sufficient proof cutoff, not a claimed physical threshold. Additional smaller-ring domains are retained in Appendix~\ref{app:extensions}.

\begin{corollary}[Finite-volume thermodynamic limit]\label{cor:limit}
At each fixed finite $t>0$, the full nonlinear optimal values along even rings converge to
\begin{equation}\label{eq:infinite}
\begin{split}
g_\infty(t)=\frac2\pi\min_{0\le s\le1/2}\int_0^2
&\frac{\lambda[1+\cosh(t\lambda)]}{\sqrt{4-\lambda^2}}\\[-2pt]
&\quad\times\abs{s-\frac{\tanh(t\lambda/2)}\lambda}\dd\lambda.
\end{split}
\end{equation}
Moreover $g_\infty(t)=t^3/(3\pi)+O(t^5)$ as $t\downarrow0$.
\end{corollary}

Uniform Riemann convergence on the compact slope interval justifies the minimum in the limit. This is a limit of finite-volume optimization values; it neither constructs an infinite-volume Markov semigroup nor exchanges the volume limit with $t\to\infty$.

\section{Enlarging support: exact Gibbs samplers}\label{sec:support}
The adjacent-pair optimum is positive on six sites, but a modest support increase permits exact reversibility. Here the positive results concern actual primitive stationary baths with $G=0$, not just the projected objective.

\begin{theorem}[Six-site support comparison]\label{thm:support}
For the six-site target~\eqref{eq:hopping}, the minimum consecutive-site support of a nontrivial primitive strictly KMS-symmetric Gibbs bath is three throughout
\[
0<t\le t_*:=\log(7+4\sqrt3),
\]
and exactly four at $t=\log16$. Four-site primitive strictly KMS-symmetric Gibbs baths exist for every finite $t>0$.

In the linear three-site class, zero defect is feasible precisely for $0<t\le t_*$. The complete nonlinear three-site threshold is not determined by this statement.
\end{theorem}

The six-site spectrum has only two distinct positive energies, so exact thermal ratios impose two interpolation conditions. The decisive issue is whether those finite spectral data can be realized by short spatial factors, not simply whether the sampled covariance is positive.

\paragraph{Three-site factors and the continuous positivity test.}
For linear three-site jumps on an even ring $N\ge6$, symmetry averaging gives the symbols
\begin{equation}\label{eq:q3}
Q_\pm(\lambda)=1+c(\lambda^2-2)\pm b\lambda.
\end{equation}
The gain/loss eigenvalues in the normalized basis $\sqrt2c_k^\dagger,\sqrt2c_k$ are $Q_\pm(\lambda_k)/(2N)$. The physical modal rates are twice these values. Crucially, local factors require
\begin{equation}\label{eq:continuous-positive}
Q_\pm(\lambda)\ge0\quad\text{for every }\lambda\in[-2,2],
\end{equation}
not merely on the finite spectrum. Conversely, the classical degree-preserving Fej\'er--Riesz theorem, reviewed with its original attribution by Dritschel and Rovnyak~\cite{dritschel2009}, supplies three-site factors whenever~\eqref{eq:continuous-positive} holds.

The resulting two-variable convex benchmark for all linear three-site competitors is given in Appendix~\ref{app:support}, Eqs.~\eqref{eq:three-opt}--\eqref{eq:cone3}. It is not a full nonlinear optimum.

To construct the three-site sampler, set $v=e^t$ and
\begin{equation}\label{eq:three-coeff}
c=\frac{(v-1)^2}{4(v^2+v+1)},\quad
b=\frac{3(v^2-1)}{4(v^2+v+1)},\quad a=1-2c.
\end{equation}
The residual square coefficient is
\begin{equation}\label{eq:remainder3}
r=a-\frac{b^2}{4c}
=-\frac{v^2-14v+1}{16(v^2+v+1)}.
\end{equation}
For $r\ge0$, use four jumps per site:
\begin{equation}\label{eq:three-jumps}
\begin{split}
L^+_{j,1}&=\frac{\sqrt c(c_{j-1}^\dagger+c_{j+1}^\dagger)
 +\frac{b}{2\sqrt c}c_j^\dagger}{\sqrt N},\\
L^-_{j,1}&=\frac{\sqrt c(c_{j-1}+c_{j+1})
 -\frac{b}{2\sqrt c}c_j}{\sqrt N},\\
L^+_{j,2}&=\sqrt{r/N}\,c_j^\dagger,\qquad
L^-_{j,2}=\sqrt{r/N}\,c_j.
\end{split}
\end{equation}
They have $D=1$, physical rates $Q_\pm(\lambda_k)/N$ and exact ratios $Q_+(1)/Q_-(1)=v$, $Q_+(2)/Q_-(2)=v^2$. All modal rates are positive even at $t_*$, where the only continuous-symbol zero is at $\lambda=-\sqrt3$, outside the six-site spectrum. The standard modal detailed-balance argument therefore gives strict KMS symmetry, the target stationary state and primitivity.

At $v=16$, by contrast, the unique zero-residual linear candidate has positive sampled rates but
\[
Q_+(-17/10)=-11/1456<0.
\]
It has no permitted three-site factorization. Excluding \emph{nonlinear} noise at this point requires more: full forbidden-tail matrices eliminate grades three through six, and a complete translated covariance constraint eliminates the six-dimensional grade-two tail kernel. Exact ranks modulo two good primes certify the rational linear system; Appendix~\ref{app:support} states the matrices, dimensions and implication for complex positive covariances. This pointwise nonlinear exclusion is not extrapolated to an interval.

\paragraph{Four-site factors.}
For a four-site construction at any finite $t>0$, put $h=\tanh(t/2)$ and
\begin{equation}\label{eq:q4}
\begin{split}
Q_\pm(\lambda)&=\tfrac15+\tfrac25\lambda^2
 \pm(b_4\lambda+d_4\lambda^3),\\
b_4&=\frac{h(1+4h^2)}{5(1+h^2)},\qquad
d_4=\frac{h(2-h^2)}{5(1+h^2)}.
\end{split}
\end{equation}
These symbols are strictly positive throughout $[-2,2]$ and have the same exact thermal ratios at $\lambda=1,2$. Their degree-three Fej\'er--Riesz factors give $2N$ translated four-site creation/loss jumps with $D=1$. Positivity and the thermal ratio again prove primitivity and exact Gibbs stationarity. Appendix~\ref{app:support} supplies the positivity proof.

\begin{figure*}[tb]
\centering
\includegraphics[width=\linewidth]{support_symbols_u16.pdf}
\caption{Continuous positivity matters on the six-site ring. At $t=\log16$, the three-site zero-residual candidate from~\eqref{eq:three-coeff} has positive values at the distinct sampled energies but becomes negative between them (right). The four-site symbol~\eqref{eq:q4} remains positive throughout the interval. These curves illustrate the displayed formulas; the nonlinear three-site exclusion also requires the complete covariance argument in Appendix~\ref{app:support}.}
\label{fig:support-symbols}
\end{figure*}

\paragraph{Larger rings: a separate linear benchmark.}
Three-site support is not sufficient for a zero-defect \emph{linear} bath on every larger ring. For every fixed even $N\ge10$, $g_{N,3}(t)>0$ for $t>0$, and
\begin{equation}\label{eq:fifth}
\begin{split}
\lim_{t\downarrow0}\frac{g_{N,3}(t)}{t^5}=\kappa_N
=\frac1{360N}\min_{\alpha,\beta\in\R}
\sum_{\lambda>0}m_\lambda\lambda
\abs{\lambda^4-\alpha-\beta\lambda^2}>0.
\end{split}
\end{equation}
In particular, $\kappa_{10}=1/360$ and $\kappa_{12}=1/720$. The strict concavity of $\sqrt x\coth(t\sqrt x/2)$ excludes an exact fit at three distinct positive energies; a fixed-size expansion gives~\eqref{eq:fifth}. No uniform-in-$N$ remainder or nonlinear three-site optimum follows.

\section{Interpretation and limitations}\label{sec:discussion}
\subsection{Noise asymmetry is not a state error}
For the explicit bath~\eqref{eq:pair-jumps}, with $G=H_0$ or another coherent term preserving each Fourier occupation, the stationary modal occupation is
\[
p_\lambda(s)=(1+s\lambda)/2,
\]
whereas the Gibbs occupation is $f_\lambda=(1+e^{-t\lambda})^{-1}$. Exact enumeration on six sites at $t=\log4$ gives
\begin{center}
\small
\begin{tabular}{@{}ccc@{}}
\toprule
$s$&$\eta$&$\tfrac12\norm{\rho_{\rm stat}-\rho_t}_1$\\
\midrule
$15/34$&$45/136$&$1870631631/13363360000$\\
$4/9$&$11/32$&$53403208673/383966122500$\\
\bottomrule
\end{tabular}
\end{center}
The first row attains the full nonlinear noise optimum. The second has strictly larger $\eta$ but strictly smaller stationary-state error: approximately $0.1390831$ instead of $0.1399821$. This is a comparison within the displayed family, not a global state-error optimum or a statement about every $\eta$ optimizer.

A related boundary occurs at $N=10$, $t=3/2$. The linear optimum is attained at $s=1/2$. Its displayed stationary state has one certainly occupied and one certainly empty mode, hence rank $256$ in dimension $1024$, while the finite-temperature Gibbs state is faithful. This conclusion depends on the specified coherent dynamics. Arbitrary mode mixing can change the stationary state without changing $\eta$; nonfaithfulness is not itself a proof of nonmixing.

For these particular dissipators, no coherent correction can restore exact target stationarity. Indeed, $[n_k,\rho_t]=0$ implies $\Tr(n_k[-\ii G,\rho_t])=0$, whereas the dissipative population derivative is $(2/N)[p_{\lambda_k}(s)-f_{\lambda_k}]$, nonzero in the displayed examples. This does not exclude other optimal dissipators or give a uniform approximate-state bound over unbounded $G$.

\subsection{What is and is not uniform}
The main optimization theorem is uniform in jump cardinality, rates, complex coefficients, spatial inhomogeneity and coherent additions, but only within its stated target and support class. It does not cover arbitrary interactions, an even-jump-only constraint, or odd rings by substitution into the even-ring formula. The finite-temperature limit is faithful; $t=0$ and $t=\infty$ are different boundaries. At $t=0$, Hermitian local nonlinear noise can have zero defect.

There are useful scoped extensions. The local heat-compression criterion applies to general even quadratic targets and actual coordinate patches. It gives cold-regime nonlinear optimality on odd rings as well as even ones, and is stable under a specified small one-body perturbation that may include disorder and pairing. A separate six-site estimate allows a small arbitrary Hermitian perturbation of the \emph{many-body logarithmic target}. These statements use different norms and are not combined into an interacting, all-volume theorem; Appendix~\ref{app:extensions} records them explicitly.

The principal open support question is the complete nonlinear three-site threshold on six sites. The linear threshold $t_*$ and the nonlinear exclusion at $\log16$ do not settle the intervening or colder temperatures. Likewise, the cutoff $N=512$ leaves many smaller even-ring temperatures outside the full nonlinear theorem, although additional finite domains are certified. Neither gap is filled by extrapolating numerical samples.

\section{Conclusions}\label{sec:conclusion}
Strict support changes the thermal-bath design problem even for free fermions. The structural result identifies flat bands as the condition for primitive KMS baths with a size-independent jump support. The quantitative result shows that enlarging the \emph{degree} of adjacent-pair noise does not lower the projected-noise cost in the certified domains. Enlarging the \emph{spatial support}, by contrast, permits exact primitive Gibbs baths on six sites. These are different resources, and the whole-circle factorization condition makes their distinction concrete.

Two natural mathematical questions remain: the full nonlinear three-site threshold on six sites, and the remaining adjacent-pair temperature domains below the sufficient cutoff $N=512$. An effective size threshold for the general flat-band obstruction would also sharpen its use. Connecting a small projected-noise defect to state accuracy or relaxation would require additional dynamical control; it is not supplied by the present normalization or rigidity theorem.

\section{Verification and reproducibility}\label{sec:formal}
Analytic proofs, executable exact certificates and the supplied Lean formalization have different scopes. Appendices~\ref{app:flat}--\ref{app:support} state the analytic reductions and finite acceptance conditions; the companion maps every claim to its unchanged native sources. Rational identities, interval covers and finite-field ranks are certificate evidence. Floating-point full-Fock and exterior-space checks test representations, not universal inequalities.

The accepted Lean endpoint covers the literal six-site adjacent-pair no-go, physical modular/Choi interfaces, grade pinching and a partial cold-regime linear-infimum comparison. It does not cover the full all-temperature optimum, all-size theorem or three-/four-site constructions. Physical attainment is proved analytically in Appendix~\ref{app:gram} but remains open \emph{in the accepted formalization}; this is not a missing mathematical argument. Appendix~\ref{app:verification} records the exact formal endpoints and historical build scope.

Appendix~\ref{app:verification} gives the exact companion directories for the historical acceptance and saved replay records. No new Lean build or full middle-interval replay is claimed. A public versioned archive identifier remains an author release task; the current bundle does not reproduce the historical Lean/mathlib environment.

\section*{Research method and contributions}\label{sec:contributions}
Mark Gladden conceived and directed AbPh at EQP AI, engineered its prototype orchestration and catalyst workflow, developed controls, and supervised research, criticism, repair, formalization and publication preparation. AI models contributed substantively to hypothesis generation, derivations, proof drafts, code, literature comparisons, criticism and writing. This reconstruction and independent editorial assessment also used substantive AI assistance.

The lineage includes repeated internal DRE, critic, blind-review and scoped Lean passes. These are internal research and verification controls, not external human peer review. Catalyst scenarios were hypothesis-generation prompts, not scientific evidence; this candidate does not establish their effectiveness. The companion distinguishes supplied historical acceptance from the new editorial audit and computational replays. No new theorem, certified domain or optimized constant was added in this editorial revision. The known coherent-completion implication is attributed explicitly to its source.

\section*{Acknowledgments and availability}
The author acknowledges the cited researchers for the structural KMS theory, quasifree covariance methods, factorization and related locality questions used here, and the Lean and mathlib communities for their verification tools. Citation does not imply participation, collaboration or endorsement. EQP AI supported the research workflow.

The companion package contains editable \LaTeX, claim and formal-scope maps, unchanged native analytic proofs and certificate sources, accepted Lean sources and compact receipts, replay instructions, and a comparison-paper source/version index. The source/version index identifies the consulted versions and their original URLs.

\clearpage\onecolumn\appendix
\numberwithin{equation}{section}
\section{Canonical noise and complete modular transport}\label{app:gram}
Let $\gamma_{2j}=c_j+c_j^\dagger$ and $\gamma_{2j+1}=\ii(c_j^\dagger-c_j)$. For an increasing index set $I$ of cardinality $m$, put
\begin{equation}
 F_I=\ii^{m(m-1)/2}\prod_{i\in I}\gamma_i.
\end{equation}
Together with the identity these form a Hermitian orthonormal basis for the normalized Hilbert--Schmidt pairing. All coefficients and all Choi matrices below use this normalization. For example, $c_j^\dagger c_j-\one/2=(\ii/2)\gamma_{2j}\gamma_{2j+1}$ is pure grade two, even though vacuum-normal ordering writes it as a number operator minus a scalar.

\subsection{Projection removes one-sided terms, not stationarity}
The Schr\"odinger noise map is $X\mapsto\sum_aL_aXL_a^\dagger$. Its normalized Choi matrix is $\sum_a\vct{L_a}\langle\!\langle L_a|$. The Choi matrix of $X\mapsto AX$ or $X\mapsto XA$ has an identity vector on one side and is annihilated by $Q$ on both sides. This applies to the anticommutator and coherent terms, as well as their algebraic KMS transforms. The completely positive part of the transformed generator has jumps $\Theta_B(L_a)=e^{-B/2}L_a^\dagger e^{B/2}$. Trace is invariant under similarity, so the image of a centered jump is centered. Therefore
\begin{equation}
 Q C((\cL-\cL^\sharp)_*)Q
 \simeq \sum_a\bigl[\ell_a\ell_a^\dagger-(T\overline{\ell_a})(T\overline{\ell_a})^\dagger\bigr].
\end{equation}
The symbol $\simeq$ denotes the isometric change to the normalized Clifford coordinate space (and, in an alternative vectorization convention, a harmless full transpose). This proves~\eqref{eq:gram}. It is the finite-dimensional canonical-noise part of the KMS structure isolated by Fagnola and Umanit\`a~\cite[Theorem~18]{fagnola2010}; Ding, Li and Lin separate this completely positive condition from the one-sided completion in their sampler construction~\cite[Lemma~9 and Theorem~10]{ding2025}. We do not replace the latter condition by the former.

\paragraph{Known coherent completion at zero defect.}
Suppose the centered noise has $\eta_B=0$, and put $S=\rho^{1/2}$ and $M=\sum_a(L_a^\circ)^\dagger L_a^\circ$. Equality of the Gram matrices makes its completely positive part KMS self-adjoint. The remaining condition is satisfied by the Hermitian solution of the Sylvester equation
\begin{equation}\label{eq:completion}
G_{\rm comp}S+SG_{\rm comp}=\frac{\ii}{2}(MS-SM).
\end{equation}
Indeed, with $K=-M/2-\ii G_{\rm comp}$ this is $KS=SK^\dagger$, which makes the one-sided map $X\mapsto K^\dagger X+XK$ KMS self-adjoint. Since $S>0$, the equation has a unique solution; in an eigenbasis of $S$, its entries are $\ii(s_n-s_m)M_{mn}/[2(s_m+s_n)]$, which form a Hermitian matrix. This is the standard completion in Ref.~\cite[Theorem~10]{ding2025}, not an additional support theorem. It leaves the jumps unchanged but gives no spatial bound on $G_{\rm comp}$ and no primitivity assertion. A different specified coherent term can still spoil symmetry and stationarity.

For any Hermitian contraction $Y$, trace-norm duality gives
\begin{equation}\label{eq:dual}
 \eta_B\ge\Tr\bigl[Y(\mathsf G-T\overline{\mathsf G}T^\dagger)\bigr]
 =\sum_a\ell_a^\dagger\bigl[Y-(T^\dagger YT)^T\bigr]\ell_a.
\end{equation}
The transpose in the second term is essential for complex coefficients. In particular, it is not legitimate to replace the bracket by $Y-T^\dagger YT$.

\subsection{Exterior transport and grade pinching}
For a quadratic $B$, similarity transports the Majoranas linearly. In the hopping convention, $T_1=\exp(tK/2)$, where $K$ is Hermitian, imaginary antisymmetric, and has norm two. More explicitly,
\begin{equation}
 K_{2j,2k+1}=\ii A_{jk},\qquad K_{2j+1,2k}=-\ii A_{jk},
\end{equation}
with $A$ the cycle adjacency matrix. The physical commutator on Majoranas is $-\ad_{H_0}$. Since $T_1T_1^T=I$, the Clifford relations are preserved and distinct transported Majoranas introduce no contraction terms. On grade $m$,
\begin{equation}
 T_m=\bigwedge{}^m T_1=e^{tK_m/2},\qquad
 K_m=\left.\sum_{r=1}^m K^{(r)}\right|_{\wedge^m\C^{2N}},\qquad K_m^T=-K_m.
\end{equation}
If $Y_m$ is an odd real spectral function of $K_m$, then
\begin{equation}\label{eq:odd-gain}
 Y_m-(T_m^\dagger Y_mT_m)^T=Y_m(1+e^{-tK_m}).
\end{equation}
All these operators act on the complete exterior space before compression to a local patch. Compressing or reconstructing after an individual tensor leg would change the map.

Pinching a Hermitian matrix onto grades is an average of unitary conjugations. Thus its trace norm cannot increase, and
\begin{equation}\label{eq:pinch}
 \eta\ge\sum_m\norm{\mathsf G_{mm}-T_m\overline{\mathsf G_{mm}}T_m^\dagger}_1.
\end{equation}
Alternatively, a block-diagonal $Y$ in~\eqref{eq:dual} ignores off-diagonal grade blocks without assuming they vanish. Both formulations allow jumps that mix grades.

\subsection{Physical attainment is an analytic statement}
For fixed $N$ and support, minimizing noise covariances exist in the finite physical class. Assign each jump to one containing patch and replace its collection of columns by a positive local covariance $A_j$. On adjacent pairs the local centered dimensions are four for linear noise and fifteen for unrestricted noise. The constraints $A_j\ge0$ and $\sum_j\Tr A_j=1$ form a compact set. Embedding these covariances into the complete coordinate space and evaluating~\eqref{eq:gram} are continuous. A minimizing covariance factors into at most $4N$ or $15N$ physical local columns. This is an analytic compactness argument; the corresponding unrestricted attainment endpoint was not accepted in the supplied Lean continuation.

\section{Strict support and flat bands}\label{app:flat}
This appendix gives the mechanism and finite-ring transfer for Theorem~\ref{thm:flat}. Let $h(z)$ be the fixed $q\times q$ Hermitian Laurent symbol of range $r$, and let $F$ be its finite set of constant eigenvalues. Write
\begin{equation}
 p_F(x)=\prod_{e\in F}(x-e),
\end{equation}
with the empty product equal to one. A vector-valued Laurent polynomial belongs to the flat subspace precisely when $p_F(h(z))a(z)=0$. This polynomial identity, rather than a choice of eigenvectors at crossings, is the useful definition.

\subsection{Positivity turns covariance support into support of each modular image}
Strict KMS symmetry implies equality of the centered noise Gram and its modular transform. Take a Clifford row whose occupied sites fit in no allowed interval. The original Gram has zero diagonal there. The transformed diagonal is a sum of nonnegative squared amplitudes. Every transformed jump therefore has zero amplitude in that row. This does \emph{not} say that its image lies in one particular interval: it lies in the span of monomials fitting in any allowed interval. The distinction matters both here and in the finite certificates.

\paragraph{An exact-kernel stability fact.}
Let $V$ be finite-dimensional, let $K\subseteq V$, and let maps $A_N:V\to W$ converge to $A_\infty$ for finite-dimensional $W$. If $K\subseteq\ker A_N$ for every sufficiently large $N$ and $\ker A_\infty=K$, then $\ker A_N=K$ eventually. To prove this, choose a fixed complement of $K$. The restriction of $A_\infty$ to that complement has a nonzero maximal minor, which remains nonzero under convergence. Thus $A_N$ is injective there; its exact vanishing on $K$ rules out an additional rotated kernel. If the limiting output has infinitely many coordinate rows, first choose finitely many whose common kernel is $K$; this is possible because $V$ is finite-dimensional.

The exact common kernel is essential. Convergence alone permits an additional weak component to rotate into a limiting kernel. The following linear and nonlinear arguments supply that exact kernel before taking a large-ring limit.

\subsection{Linear noise: a common exact kernel}
Average the positive covariance over lattice translations and the gauge symmetry. Write $a_\mu(z)$ for the loss wave functions and $b_\nu(z)$ for the gain wave functions. Their jumps are $c(a_\mu)$ and $c^\dagger(b_\nu)$ in the convention of Section~\ref{sec:obstruction}. The averaged loss and gain covariances, respectively $A$ and $B$, obey
\begin{equation}\label{eq:flat-linear-residual}
 A(z)=c_N\sum_\mu a_\mu(z)a_\mu(z)^\dagger,\quad
 B(z)=c_N\sum_\nu b_\nu(z)b_\nu(z)^\dagger,\quad
 B(z)=e^{-\beta h(z)/2}A(z)e^{-\beta h(z)/2}
\end{equation}
on the finite momentum grid. Each covariance has Laurent radius at most $R-1$ and is positive on the \emph{whole} circle, because it is built from actual local amplitudes. Unwrapping an interval crossing the seam only changes a common phase, which cancels in its covariance.

The coefficients of $A,B$ range over a fixed finite-dimensional space. For the residual in~\eqref{eq:flat-linear-residual}, the discrete squared-norm Gram converges to its circle-integral Gram. Its continuous nullspace is an exact nullspace on every grid. The continuous Gram is strictly positive on the orthogonal complement of that common kernel; applying the exact-kernel fact above, for sufficiently large $N$, discrete and continuous kernels agree. This argument requires no bound on the coefficients and does not confuse a small singular value with an exact zero.

On a regular spectral chart of $h$, all spectral projectors and energies are algebraic functions of $z$. The diagonal block of~\eqref{eq:flat-linear-residual} for energy $E(z)$ equates algebraic matrices with their multiple by $e^{-\beta E(z)}$. An exponential of a nonconstant algebraic function is not algebraic: on its compact branched cover a pole produces an essential singularity. Thus the diagonal block of $A$ on every dispersive branch vanishes. Positivity eliminates its cross blocks and then each individual amplitude on that branch. The resulting Laurent identities $p_F(h)a_\mu=p_F(h)b_\nu=0$ extend across crossings. Persistent multiplicities are handled by distinct algebraic energy branches, not by assuming simple spectrum. The exceptional regular-chart set is finite after passing to these branches.

\subsection{Nonlinear noise: relative coordinates retain the obstruction}
For a homogeneous degree $m\ge2$, apply the algebraic spectral projectors separately to all $m$ momentum legs before comparing exponential factors. A local input is a Laurent tensor of bounded degree. On a fixed total-momentum fiber $z_1\cdots z_m=w$, an output of bounded spatial diameter is a Laurent polynomial in relative coordinates, with analytic dependence on the center variable $w$. The required analyticity follows from the factorial decay of finite-range matrix-exponential coefficients.

A projected coefficient is multiplied by the exponential of a signed sum of the one-leg energies. If a nonzero bounded-degree input has bounded-diameter output, this exponential must be algebraic in the relative coordinates. Its exponent must therefore be constant there. On an open set of $w$, differentiating with respect to the independent coordinates gives
\begin{equation}
 z_i f_i'(z_i)=z_m f_m'(z_m),\qquad i<m,
\end{equation}
for the signed branch functions $f_i$. The center variable $w$ also ranges over an open set. Thus $z_i$ and $z_m$ can be varied independently on regular charts, including when $m=2$; the displayed expressions must be one constant. A nonzero constant would integrate to a logarithm, which is not algebraic. Consequently all $f_i$ are constant: every participating leg is flat. Cancellation between opposite dispersive branches on an isolated total-momentum fiber cannot support a nonzero local Laurent tensor on an open set.

To transfer this infinite-lattice fact exactly, let $\mathcal K_R^{(m)}$ be the finite-dimensional space of local tensors satisfying the flat identities on every leg. On this space, $e^{\pm\beta h/2}$ is the Lagrange interpolation polynomial of degree at most $|F|-1$. Its output diameter is at most
\begin{equation}
 S=R+2r\max\{|F|-1,0\}.
\end{equation}
The infinite-lattice map to rows of diameter greater than $S$ has kernel exactly $\mathcal K_R^{(m)}$. Since its input space is finite-dimensional, finitely many forbidden rows already separate the complement. The corresponding finite-ring entries converge to the infinite entries by the exponential series, whose omitted winding paths have factorially small total weight. Meanwhile the periodized flat space remains an \emph{exact} kernel, by polynomial interpolation. A nonzero rank minor therefore persists for all sufficiently large rings. This establishes equality of kernels, not just convergence of a tail norm. There are only finitely many grades $m\le2qR$, so one size threshold works for all of them. No effective bound for this threshold is supplied.

\subsection{Nonprimitivity and the converse}
All centered jumps lie in the CAR algebra of flat modes. For sufficiently large rings with a dispersive band, choose an occupied dispersive mode outside the flat eigenspace and its number projection $n$. This even observable commutes with every jump and with the target state. The carré-du-champ identity gives $\ip{n}{\cS(n)}_\rho=0$ for a strictly KMS-symmetric generator $\cS$. Such a generator is self-adjoint and nonpositive in the KMS Hilbert space, so $\cS(n)=0$. This argument does not presuppose that its internal coherent term commutes with $n$. Adding the physical Hamiltonian derivation preserves this fixed observable because $[H,n]=0$. The semigroup is not primitive. If there are no flat bands, every centered jump vanishes.

Conversely, if all bands are flat, $e^{\pm\beta h/4}$ is a polynomial in $h$ of degree at most $|F|-1$. Its real-space columns are supported in intervals of width at most $2r(|F|-1)+1$. The creation and annihilation jumps of Section~\ref{sec:obstruction} have positive commuting modal rate matrices with thermal ratios. They yield a primitive strictly KMS-symmetric Gaussian bath. The gain/loss stationarity and uniqueness mechanism is the one made explicit by Firanko, Goldstein and Arad~\cite[Claim~4.2 and Appendix~C]{firanko2024}; here polynomial functional calculus gives strict support. The obstruction is not a limitation on their general Gaussian construction or on quasi-local filtered samplers.

\section{Weighted-median optimum and its volume limit}\label{app:linear}
Average successively over translations, gauge rotations $c_j\mapsto e^{\ii\theta}c_j$, reflection $c_j\mapsto c_{-j}$, and the staggered particle--hole symmetry $c_j\mapsto(-1)^jc_j^\dagger$. For even $N$ each preserves the target, support class and $D$. The covariance objective is convex because its residual is real-linear in the covariance; averaging therefore cannot increase it. Gauge averaging removes anomalous charge blocks, translation gives Fourier symbols, reflection makes them even, and staggered particle--hole symmetry relates gain at $k$ to loss at $k+\pi$. In the adjacent-pair linear class the resulting creation and loss symbols are affine in the adjacency energy. The remaining feasible parameter is $0\le s\le1/2$, with normalized coefficients $a(1\pm s\lambda)$ and $a=1/(2N)$. The endpoint constraint follows from positivity on the continuous circle, not just the finite spectrum. Factoring the affine symbols gives~\eqref{eq:pair-jumps}. Each pair combination $c_j\pm c_{j+1}$ has normalized squared Hilbert--Schmidt norm one, and summing its four rates at each site gives $2a$. Thus $D=2Na=1$. Direct modal evaluation gives~\eqref{eq:median}.

A direct dual certificate also proves the lower bound for every unaveraged complex patch. Give an odd spectral function $Y_1$ of $K$ positive-energy weights $y_\lambda\in[-1,1]$. Its local gain has eigenvalues $h\pm|b|$, where
\begin{equation}\label{eq:linear-dual}
 h=-\frac2N\sum_{\lambda>0}m_\lambda\sinh(t\lambda)y_\lambda,\qquad
 b=\frac1N\sum_{\lambda>0}m_\lambda\lambda[1+\cosh(t\lambda)]y_\lambda.
\end{equation}
At an interior weighted median choose $y_\lambda=\operatorname{sgn}(s-r_\lambda)$ away from ties and choose the tie weights so that $b=0$. Then $h=g_N$. If the median is clipped at $s=1/2$, the constrained subgradient gives $b\le0$ and $h+b=g_N$. The lower endpoint is not active for $t>0$. In either case the local gain is at least $g_N I_4$. Equation~\eqref{eq:dual} proves the claim without assumptions on translation symmetry or real coefficients of a competitor.

For $N\ge6$ even there are at least two distinct positive energies. The function $\lambda\mapsto\tanh(t\lambda/2)/\lambda$ is strictly decreasing for $\lambda>0$, so no single feasible slope cancels all residuals. For $N=4$ only one positive energy occurs, and its required slope is feasible. On six sites the energy-two weight dominates the energy-one weight, yielding $s=\tanh(t)/2$ and~\eqref{eq:six-value}.

At fixed $t$, the finite objectives converge uniformly in $s\in[0,1/2]$ to their cosine-circle integral. The substitution $\lambda=2\cos\theta$ gives~\eqref{eq:infinite}; uniform convergence and compactness allow passage of the minimum. For small $t$, write
\begin{equation}
 s=t/2-t^3 z/24+O(t^5),\qquad
 \frac{\tanh(t\lambda/2)}\lambda=t/2-t^3\lambda^2/24+O(t^5).
\end{equation}
The leading minimization chooses the median of $\lambda^2$ with measure $\lambda\,\dd\lambda/\sqrt{4-\lambda^2}$, namely $z=3$. Since
\begin{equation}
 \int_0^2\frac{\lambda\abs{\lambda^2-3}}{\sqrt{4-\lambda^2}}\dd\lambda=2,
\end{equation}
the coefficient is $1/(3\pi)$. Uniform Taylor bounds on $[0,2]$ give the stated $O(t^5)$ remainder. The passage from linear values to full nonlinear values in Corollary~\ref{cor:limit} uses only the eventually valid all-temperature theorem, not an infinite-volume optimization construction.

\section{All-temperature certificates on six sites}\label{app:six}
Put $v=e^t>1$ and use $P(v)$ from~\eqref{eq:six-gap}. The gain needed on nonlinear grades is
\begin{equation}
 h(v)=g_6(t)+\Delta_6(t)
 =\frac{(v-1)^3(v+1)(v^2+4v+1)(v^4-v^3+6v^2-v+1)}{36v^2P(v)}.
\end{equation}
The proof constructs a Hermitian contraction separately on each complete grade. It is an exact rational-function calculation, not numerical spectral optimization.

\subsection{The one- and two-leg spectral witnesses}
The distinct spectra of $K_1$ and $K_2$ are, respectively, $\{-2,-1,1,2\}$ and $\{-4,-3,\ldots,4\}$. Define their spectral projectors algebraically by
\begin{equation}
 \Pi_{m,e}=\prod_{f\in\spec(K_m)\setminus\{e\}}\frac{K_m-fI}{e-f}.
\end{equation}
Let $E_m$ embed the grade-$m$ coordinates of the adjacent patch with Majoranas $0,1,2,3$. An odd spectral witness has the exact patch gain
\begin{equation}\label{eq:patch-spectral}
 \sum_{e>0}y_e\left[(1+v^{-e})E_m^\dagger\Pi_{m,e}E_m
 -(1+v^e)E_m^\dagger\Pi_{m,-e}E_m\right].
\end{equation}
For $m=1$, use $y_1=-1$ and $y_2=v(v+1)^2/(v^2+1)^2$. Their magnitudes are at most one, because
\begin{equation}
 1-y_2=\frac{(v-1)^2(v^2+v+1)}{(v^2+1)^2}\ge0.
\end{equation}
Equation~\eqref{eq:patch-spectral} is $g_6(t)I_4$.

For $m=2$, use $y_1=1$, $y_2=-1$ and
\begin{equation}\label{eq:y2}
 y_3=\frac{v(v-1)^4(v^2+v+1)}{(v^2-v+1)P(v)},\qquad
 y_4=-\frac{v^2(v^6-7v^5-3v^4-6v^3-3v^2-7v+1)}{(v^4+1)P(v)}.
\end{equation}
The resulting matrix~\eqref{eq:patch-spectral} is exactly $h(v)I_6$. To check the global contraction, $y_3\ge0$ is immediate; the numerator of $1-y_3$, after substituting $v=1+w$, has descending coefficients
\begin{equation}
 (1,7,25,62,108,126,98,48,12).
\end{equation}
The other two inequalities follow from
\begin{align}
 1-y_4&=\frac{(v-1)^2(v^2+1)(v^2+v+1)^3}{(v^4+1)P(v)},\\
 1+y_4&=\frac{(v^2-v+1)(v^8+2v^7+v^6+12v^5+16v^4+12v^3+v^2+2v+1)}{(v^4+1)P(v)}.
\end{align}
Thus $0\le y_3\le1$ and $|y_4|\le1$ on the full temperature domain. Subtracting $g_6$ from the scalar gain gives exactly~\eqref{eq:six-gap}. All patch identities follow by finite polynomial multiplication of the displayed projectors; the supporting certificate records the complete rational $4\times4$ and $6\times6$ compressed projectors and verifies every cyclic patch, including the wrap pair.

\subsection{The full forbidden tails in grades three and four}
Let $P_{\mathrm{tail},m}$ project onto monomials whose sites fit in no adjacent pair anywhere on the ring. Use $Y_m=-P_{\mathrm{tail},m}$. It vanishes on all original local columns, and its gain is
\begin{equation}
 \norm{P_{\mathrm{tail},m}T_m\overline\ell}_2^2.
\end{equation}
There are $196$ forbidden grade-three rows and $489$ forbidden grade-four rows, with respectively four and one local columns. None may be discarded. With $u=e^{t/2}$, the exact tail Gram is computed by Cauchy--Binet as
\begin{equation}\label{eq:tail-cb}
 G_m=\bigwedge{}^m[(T_1^\dagger T_1)_{\mathrm{patch},\mathrm{patch}}]
       -W_{\mathrm{allowed},m}^\dagger W_{\mathrm{allowed},m}.
\end{equation}
There are $24$ allowed grade-three rows and six allowed grade-four rows. The grade-three Gram is $dI_4$ plus entries $(0,3)=\ii o$, $(3,0)=-\ii o$, $(1,2)=-\ii o$, $(2,1)=\ii o$. Its eigenvalues are $d+o,d-o$, each twice. The grade-four Gram has one eigenvalue. Each of these three eigenvalues satisfies
\begin{equation}\label{eq:tail-positive}
 \lambda_m-h(u^2)=\frac{(u-1)^2P_m(u)}{c_m u^{k_m}P(u^2)}>0\quad(u>1),
\end{equation}
where $c_m>0$ and every coefficient of $P_m$ is strictly positive. The companion's \texttt{DRE14/derivations/}\allowbreak\texttt{EXACT\_CERTIFICATES.md} lists the three complete factorizations and coefficient vectors. They are independently regenerated from~\eqref{eq:tail-cb} by \path{DRE14/code/exact_tail_and_robustness.py}; direct enumeration of every forbidden row at two rational $u$ values is a separate interface check, not the all-temperature proof. The proof of~\eqref{eq:tail-positive} is the symbolic factorization and positivity of its coefficients.

The direct sum of these four contractions is a contraction on the full coordinate space. By~\eqref{eq:dual}, every centered physical jump contributes at least $g_6\norm{\ell_1}^2+h\sum_{m=2}^4\norm{\ell_m}^2$. Summing proves Theorem~\ref{thm:nonlinear} on six sites. Positivity of $\Delta_6$ makes the rigidity implication immediate. At $t=0$ a nonlinear Hermitian jump can instead have $D>0$ and $\eta=0$, so the strict temperature restriction is necessary.

\begin{figure}[tb]
\centering
\includegraphics[width=0.62\linewidth]{six_site_coefficients.pdf}
\caption{Six-site exact optimum $g_6$ and certified nonlinear penalty $\Delta_6$. Their different high-temperature scales, $g_6\sim t^3/6$ and $\Delta_6\sim5t^9/432$, make the near-optimizer estimate weak at fixed absolute tolerance as $t\downarrow0$. The penalty is not an achieved nonlinear-only optimum. The plot illustrates the displayed exact formulas; it is not a certificate.}
\label{fig:six-coefficients}
\end{figure}

\subsection{A finite-dimensional interacting neighborhood}
The same witness gives a robust, but not optimal, statement for perturbed targets. Let $B=\tau H_0+E$, with arbitrary Hermitian $E$ and $r=\norm E$. On normalized Hilbert--Schmidt space, Duhamel's formula and $\spec(H_0)\subset[-4,4]$ give
\begin{equation}
 \norm{e^{-\ad_B/2}-e^{-\ad_{\tau H_0}/2}}\le\sigma:=v^4re^r.
\end{equation}
The local heat eigenvalues are $\lambda_+$ twice and $\lambda_-$ twice, where
\begin{equation}
 \lambda_+=\frac{2v^2+3v+v^{-1}}6,\qquad
 \lambda_-=\frac{2v^{-2}+v+3v^{-1}}6.
\end{equation}
The maximum local modular amplification over grades one through four is $A_t=\lambda_+\max(1,\lambda_-)$. Applying the same full-space contraction before and after perturbation yields
\begin{equation}\label{eq:interacting}
 \eta_B\ge\bigl[g_6(t)-2A_t\sigma-\sigma^2\bigr]D.
\end{equation}
No grade-preservation assumption is made for the perturbed transport. At $\tau=\log4$, $g_6=45/136$, $A_t=59/8$, and $r\le2^{-15}$ implies $\sigma\le256/32767$. The exact rational comparison
\begin{equation}
 (59/4)\sigma+\sigma^2\le\frac{123793728}{1073676289}<\frac{45}{272}
\end{equation}
proves $\eta_B\ge45D/272$. Here $\norm E$ is a \emph{many-body} operator norm on the fixed 64-dimensional space; this is not a volume-uniform interacting theorem.

\section{Uniform-in-size nonlinear certificates}\label{app:uniform}
We give the analytic reductions and finite acceptance criteria for the three rows of~\eqref{eq:regime-penalties}. All sizes and temperature intervals in this appendix are part of the statements. The included programs use exact rational or outward-dyadic arithmetic; numerical witness discovery is not acceptance evidence.

\subsection{The complete two-leg compression}
On the four-Majorana patch let $M_{03}=\ii$, $M_{30}=-\ii$, $M_{12}=-\ii$, $M_{21}=\ii$, with other entries zero, so $M^2=I$. For even $N$,
\begin{equation}\label{eq:walk}
 PK^nP=\begin{cases}w_N(n)I,&n\text{ even},\\
 \tfrac12w_N(n+1)M,&n\text{ odd},\end{cases}\qquad
 w_N(n)=\sum_{j=0}^n\binom nj\one_{\{n-2j\equiv0\pmod N\}}.
\end{equation}
For a symmetric function $f$ of two one-body energies, complete exterior transport followed by local compression gives
\begin{equation}\label{eq:compression}
 \mathcal C[f]=\mathbb E_N[f]I_6
 +\mathbb E_N[(x+y)f/4]\,\mathrm d\Gamma(M)
 +\mathbb E_N[xyf/4]\,\bigwedge{}^2M.
\end{equation}
Here $\mathbb E_N$ is the normalized product average over the cosine grid. Polynomial verification follows from~\eqref{eq:walk}; uniform approximation extends it to the entire functions used below. Both tensor legs act before restricting to the exterior space. In particular, the physical antisymmetry is retained without an intermediate reconstruction.

For a real polynomial $p$ odd under $(x,y)\mapsto(-x,-y)$, write $E=x+y$ and define
\begin{equation}\label{eq:IVW}
 I_p=-\mathbb E_N[p\sinh(tE)],\quad
 V_p=\mathbb E_N[(E/2)(1+\cosh(tE))p],\quad
 W_p=-\mathbb E_N[(xy/4)p\sinh(tE)].
\end{equation}
The local dual gain is $I_pI_6+(V_p/2)\mathrm d\Gamma(M)+W_p\bigwedge^2M$. Thus two exact equations, $V_p=W_p=0$, produce a scalar gain; merely estimating its trace is insufficient.

\subsection{The hot interval}
For $0<t\le1/2$, use the globally bounded degree-33 seed
\begin{equation}
 Z=\frac{x^3-3x+y^3-3y}{4},\qquad
 F_5(z)=\frac{\int_0^z(1-u^2)^5\dd u}{\int_0^1(1-u^2)^5\dd u},\qquad Y_0=F_5(Z).
\end{equation}
The Chebyshev interpretation of $Z$ gives $|Z|\le1$ on $[-2,2]^2$; monotonicity of $F_5$ gives $\norm{Y_0}\le1$. Set
\begin{equation}
 B_0=(x+y)/4,\qquad B_1=xy(x+y)/8-(x+y)/4,
 \qquad\widetilde Y=Y_0+t^2(\alpha B_0+\beta B_1).
\end{equation}
Both $B_j$ have norm at most one. Choose $\alpha,\beta$ by the exact two equations canceling the nonscalar components in~\eqref{eq:IVW}, regularized at $t=0$. Their regularized system $A(t)(\alpha,\beta)^T=-r(t)$ has
\begin{equation}
 A(0)=\begin{pmatrix}-1/4&0\\-1/2&-1/4\end{pmatrix},\quad
 r(0)=(-c/16,-c/4)^T,\qquad c=96751809/67108864.
\end{equation}
The complete rational interval certificate proves, for every even $N\ge38$ and $z=t^2\in[0,1/4]$,
\begin{equation}\label{eq:hot-certificate}
 \det A>1/32,\quad 6/25\le-\alpha\le37/100,\quad
 63/100\le-\beta\le73/100,\quad
 \frac{\widetilde h}{t^3(1+t^2/3)}\ge11/100,
\end{equation}
where $\widetilde hI_6$ is the exact local gain, continuously regularized at zero. A separate global Bernstein-polynomial certificate gives $\norm{\widetilde Y}\le1+t^2/3$. Dividing by this bound yields a contraction; a triangle bound would be too weak.

For completeness, the finite reduction is as follows. Regularized functions are expanded through $z^{10}$. Retained spatial degree is at most $33+23=56$. Compute exact cyclic moments for $N=38,40,\ldots,56$ and line moments for all even $N\ge58$. In the latter cases equality of retained moments is exact. The entire omitted series, including every future winding, is bounded entrywise by $Cz^{11}$, with constants
\begin{equation}
 \frac{8\,4^{22}}{2\cdot22!},\quad \frac{8\,4^{23}}{23!},\quad
 \frac{8\,4^{24}}{2\cdot24!},\quad\frac{8\,4^{25}}{25!}
\end{equation}
for the respective regularized system, residual and scalar terms. These follow from $\norm E\le4$ and $e^2<8$. Rational Horner evaluation and interval Cramer's rule verify~\eqref{eq:hot-certificate} on 6,644 closed cells covering the eleven cases. Exact polynomial bounds control the global norm. The same certificate bounds the feasible linear cost and complete grade-three/four tails, giving the nonlinear penalty $t^3/1024$. The native proof specifies the smaller-size comparator cases and the tail remainders; \texttt{DRE18/code/exact\_interval\_certificate.py} regenerates the coverage, inequalities and partition hashes. This is a whole-interval proof, not extrapolation from a mesh.

\subsection{The middle interval}
On $1/2\le t\le5/2$, the frozen file \texttt{DRE20/data/middle\_witnesses.json} contains 33 symmetric polynomials of total degree 15 in $X=x/2,Y=y/2$, expanded in
\begin{equation}
 \phi_{ij}(X,Y)=\frac{T_i(X)T_j(Y)+T_j(X)T_i(Y)}2,
 \quad 0\le i\le j,\quad i+j\le15,\quad i+j\text{ odd}.
\end{equation}
Each coefficient is an integer divided by $10^{10}$. The centers are $1/2+k/16$, $k=0,\ldots,32$, with radius $1/32$ clipped at the endpoints. Their intervals cover the domain. Exact Bernstein subdivision into 3,810 rectangles proves $\norm p\le103/100$ for each seed on the whole square. No sampled spectral norm is used.

At each $N,t$ in a seed interval solve the exact system
\begin{equation}
 \begin{pmatrix}V_{B_0}&V_{B_1}\\W_{B_0}&W_{B_1}\end{pmatrix}
 \binom uv=-\binom{V_p}{W_p},\qquad
 Y=\frac{p+uB_0+vB_1}{103/100+|u|+|v|}.
\end{equation}
The certificate bounds the determinant away from zero, so the exact real coefficients exist; its intervals merely enclose them. This $Y$ is a global contraction with scalar local gain
\begin{equation}
 h=\frac{I_p+uI_{B_0}+vI_{B_1}}{103/100+|u|+|v|}.
\end{equation}
The acceptance inequality is $h\ge U_N(t)+t^3/16384$, where $U_N$ is the cost of an explicitly feasible linear bath and therefore $U_N\ge g_N$.

The line moments are exact integers:
\begin{equation}\label{eq:cheb-moments}
 \mathbb E[T_i(\cos\theta)T_j(\cos\phi)(x+y)^n]
 =\sum_{k=0}^n\binom nk\binom{k}{(k-i)/2}\binom{n-k}{(n-k-j)/2},
\end{equation}
where invalid binomial entries are zero. Taylor order 47 gives maximal retained spatial degree 63, below the winding threshold for $N\ge512$. An $I$ or $W$ remainder for a polynomial of supremum norm $C$ is at most
\begin{equation}
 C e^{10}\frac{(4t_{\rm hi})^{48}}{48!},
\end{equation}
and the $V$ remainder is at most twice this. The checker uses the rational bound $e^{10}<22027$. All arithmetic is rounded outward to 96 fractional binary bits; an interval reciprocal containing zero is rejected.

To bound $U_N$, each seed supplies rational $r>1,y>0$ with $r^2+y^2=4$ and uses $s(t)=\tanh(rt/2)/r$. The exact inequality $(2-r)e^{rt_{\rm hi}}<2+r$ ensures $s<1/2$. For
\begin{equation}
 q_t(\lambda)=\sinh(t\lambda)-s(t)\lambda[1+\cosh(t\lambda)],
\end{equation}
the only sign changes occur at $0,\pm r$. The continuum integral is enclosed by its signed polynomial series; substitution $\lambda=\sqrt{4-u^2}$ reduces its coefficients to
\begin{equation}
 \int_0^2\operatorname{sgn}(u^2-y^2)(4-u^2)^k\dd u
 =\sum_{j=0}^k\binom kj4^{k-j}(-1)^j
 \frac{2^{2j+1}-2y^{2j+1}}{2j+1}.
\end{equation}
The numerator series is retained through degree 39, with remainder at most $6e^{15/2}(3t_{\rm hi})^{40}/40!$; the positive denominator is bounded through degree 40. Rational exponential and Machin-series bounds suffice.

The finite-grid error is controlled analytically, rather than by a single large-ring computation. With
\begin{equation}
 M_1=1+(4t+1)e^{2t},\qquad M_2=1+(8t^2+8t+1)e^{2t},
\end{equation}
the derivative variation of $|q_t(2\cos\theta)|$ is at most $2\pi M_2+12M_1$. Its Fourier coefficients give
\begin{equation}
 |\mathrm{grid\ mean}-\mathrm{circle\ mean}|
 \le\frac{\pi(2\pi M_2+12M_1)}{6N^2}.
\end{equation}
The checker substitutes $N=512$ and rational upper bounds, proving all larger sizes at once.

For grades three and four, on $[1/2,3/4]$ exact signed exterior walks through order 15 bound the complete first forbidden tails. Their first Grams are $3I$ and $4I$. An entire remainder bounded by $2e^{4T}4^{16}T^{15}/16!$, $T=3/4$, leaves at least half the normalized leading amplitude, yielding a tail gain at least $3t^2/16$. On $[3/4,5/2]$, the patch heat eigenvalues are $a,a,b,b$, $a\le b$. The minimum amplifications are $a^2b$ and $a^2b^2$, hence trace floors $a^2b-1$ and $a^2b^2-1$. Odd Taylor polynomials of degree 47 bound $e^x$ from below for every real $x$; nonnegative spectral weights transfer those bounds to $a,b$. The same comparator $U_N+t^3/16384$ is used for both regimes. Exact splitting at $3/4$ leaves no gap.

The program \texttt{DRE20/code/exact\_middle\_certificate.py} verifies these inequalities on 2,110 rational temperature cells with recorded minimum absolute slack greater than $1/20000000$. Its frozen seeds, arithmetic engine, retained moment rules, complete coverage and analytic remainder estimates are all necessary parts of the certificate. Neither the checker nor the bridge from its inequalities to the physical model is claimed to be Lean-verified.

\subsection{The cold interval and a general heat-compression criterion}
For any physical quadratic target let
\begin{equation}
 a=\min_{\text{adjacent patches }P}\lambda_{\min}(P e^{\tau K}P).
\end{equation}
Principal-minor compression of complete exterior transport gives reversed grade-$m$ mass at least $a^mD_m$. If $a\ge1$, trace norm and grade pinching give
\begin{equation}\label{eq:cold-general}
 \eta\ge g_{\lin}D_1+(a^2-1)D_{\NL},\qquad a-1\le g_{\lin}\le a+1.
\end{equation}
The upper bound uses a feasible single-patch linear column from a lowest heat eigenvector and does not assert that this column is optimal. If $a>2$, it follows that
\begin{equation}
 \eta\ge g_{\lin}D+(a-2)(a+1)D_{\NL}.
\end{equation}
Here $g_{\lin}$ is the actual physical linear minimum, including for odd rings or perturbed quadratic targets.

For the cosine ring, the two relevant local heat eigenvalues are
\begin{equation}
 a_\sigma(t)=\frac1N\sum_{k=0}^{N-1}(1-\sigma\lambda_k/2)e^{\sigma t\lambda_k},\quad
 \sigma=\pm1,\qquad a(t)=\min(a_+(t),a_-(t)).
\end{equation}
Each $a_\sigma$ is convex and equals one at zero. It is not necessary, and would not be generally valid, to assert that their minimum is convex. The odd Taylor lower bound through degree 15 gives
\begin{equation}
 a_\sigma(t)\ge\sum_{n=0}^{15}\frac{(\sigma t)^n}{n!}
       [w_N(n)-\sigma w_N(n+1)/2].
\end{equation}
At $t_0=5/2$, exact evaluation for $N=6,\ldots,16$ and the common line case $N\ge17$ proves $a_\sigma(t_0)>33/16$. Convexity separately for each sign then yields $a(t)\ge1+17t/40$ for $t\ge5/2$. The penalty in~\eqref{eq:regime-penalties} follows; it is at least $49/256$. Combining this with the overlapping hot and middle intervals proves~\eqref{eq:large-gap} without extrapolation or a zero-temperature assertion.

\section{Three- and four-site support certificates}\label{app:support}
\subsection{The continuous positive cone and six-site interpolation}
A translated family of local linear amplitudes has a nonnegative trigonometric covariance on the entire circle. Reflection and particle--hole averaging give~\eqref{eq:q3}, with normalization $a+2c=1$, where $a=1-2c$. The condition is $a+c\lambda^2\ge|b|\lambda$ for $0\le\lambda\le2$. Minimizing $(a+c\lambda^2)/\lambda$ gives exactly the two cases in~\eqref{eq:cone3}. Conversely the classical scalar Fej\'er--Riesz theorem factors each positive trigonometric polynomial without increasing its Laurent degree~\cite{dritschel2009}. Degree two means an amplitude on three consecutive sites. This proves both directions of the local feasible cone and the optimization formula~\eqref{eq:three-opt}.

The exact linear optimum is consequently
\begin{equation}\label{eq:three-opt}
\begin{split}
g_{N,3}(t)=\frac2N\min_{(b,c)\in\mathcal P_3}
 \sum_{\lambda>0}m_\lambda[1+\cosh(t\lambda)]\\[-2pt]
 {}\times\abs{b\lambda-[1+c(\lambda^2-2)]\tanh(t\lambda/2)},
\end{split}
\end{equation}
where the compact feasible set is
\begin{equation}\label{eq:cone3}
\begin{cases}
-\tfrac12\le c\le\tfrac16,\quad |b|\le\tfrac12+c,\quad\text{or}\\
\tfrac16\le c\le\tfrac12,\quad b^2\le4c(1-2c).
\end{cases}
\end{equation}
This is a two-variable convex minimization over all linear competitors, not a nonlinear optimum.

On six sites the only positive energies are $1,2$. Zero modal defect imposes $Q_+(1)=vQ_-(1)$ and $Q_+(2)=v^2Q_-(2)$, $v=e^t$. Together with normalization, these equations give the unique coefficients~\eqref{eq:three-coeff}. Completing the square gives
\begin{equation}
 Q_\pm(\lambda)=\left(\sqrt c\,\lambda\pm\frac b{2\sqrt c}\right)^2+r.
\end{equation}
Thus $1<v\le7+4\sqrt3$ supplies the explicit factors~\eqref{eq:three-jumps}. At the endpoint, $c=1/5$, $b=2\sqrt3/5$, and $Q_+(\lambda)=(\lambda+\sqrt3)^2/5$. No sampled energy is a zero. Above this endpoint the vertex $-3(v+1)/[2(v-1)]$ lies in $[-2,2]$ and the square residual is negative. Hence no physical three-site linear covariance has zero defect there. At $v=16$, the exact value $Q_+(-17/10)=-11/1456$ is a finite countercontrol to checking positivity only at the ring momenta.

Strictly positive modal gain and loss rates with the thermal ratio yield a unique faithful Gaussian invariant state and strict KMS symmetry, by the standard commuting-rate construction~\cite[Claim~4.2]{firanko2024}. The Gibbs state here is the full-Fock state, not its restriction to a particle sector. The square factors give physical modal rates $Q_\pm/N$; their sum has total centered intensity one.

\subsection{Complete nonlinear exclusion at \texorpdfstring{$t=\log16$}{t = log 16}}
A three-site patch has six Majoranas. At this temperature $q=e^{t/2}=4$, so the modular coefficients are rational in a suitable phase gauge. For a Clifford label $I$, use the gauge factor $\prod_{i\in I}\ii^{i\bmod2}$. Let $H=e^{(t/2)A_6}$, with entries indexed by cyclic distance $d=0,1,2,3$:
\begin{equation}
 h_0=\frac{q^2+q^{-2}+2q+2q^{-1}}6,\quad
 h_1=\frac{q^2-q^{-2}+q-q^{-1}}6,\quad
 h_2=\frac{q^2+q^{-2}-q-q^{-1}}6,\quad
 h_3=\frac{q^2-q^{-2}-2q+2q^{-1}}6.
\end{equation}
The inverse heat entries are $(-1)^dh_d$. In this gauge the modular exponential has diagonal species blocks $(H+H^{-1})/2$ and off-diagonal species blocks $-(H-H^{-1})/2$. Multiplying its odd-Majorana columns by $-1$ includes adjunction and gives the rational reversal matrix $J_1$, with $J_1^2=I$. Its full compound matrix is $J_m$.

Let $E_m$ embed one three-site patch and let $A_m$ be the rows of $J_mE_m$ whose occupied sites fit in no three-site interval anywhere on the ring. All rational denominators are invertible at both primes $1009$ and $1013$. Exact elimination gives the following ranks at each prime:
\begin{center}
\begin{tabular}{rrrrr}\toprule
Grade & Local columns & Forbidden rows & Rank & Nullity\\\midrule
2&15&12&9&6\\3&20&124&20&0\\4&15&411&15&0\\5&6&756&6&0\\6&1&918&1&0\\\bottomrule
\end{tabular}
\end{center}
Full column rank modulo a good prime proves full column rank over $\mathbb Q$, hence over $\mathbb C$. Grades three through six are excluded by the forbidden-tail condition alone.

For grade two, first average the positive covariance over translations; this preserves nonzero intensity and exact noise symmetry. Over each finite field let $K$ be a basis for the six-dimensional kernel of $A_2$. Put $F_j=U_jE_2K$ and $R_j=U_jJ_2E_2K$, where $U_j$ includes the exact fermionic reordering signs. The residual map on 36 unconstrained entries is
\begin{equation}\label{eq:rank-map}
 X\longmapsto\sum_{j=0}^5\left(F_jXF_j^T-R_jX^TR_j^T\right).
\end{equation}
Its rank is 36 at both primes. Together with the two-sided tail equations, the full covariance system consequently has rank $(15^2-6^2)+36=225$. This certifies a nonzero maximal minor of the full rational system. It does not assume that a finite-field nullspace basis lifts to a rational basis.

For a physical Hermitian covariance $B$, conjugation equals transposition. Positivity of the forbidden reversed block forces both $A_2B=0$ and $BA_2^T=0$. Thus the displayed full system is necessary even for complex jumps, and its injectivity excludes every nonzero degree-two covariance. Grade one is excluded by the preceding continuous-symbol threshold. Positivity of all diagonal grade intensities then forces every centered jump to vanish; cross-grade coherences cannot evade the conclusion. The exact matrices and eliminations are generated by \texttt{DRE21/code/exact\_nonlinear\_exclusion.py}. The separate full-Fock tests check the phase gauge against actual Gibbs conjugation; they are diagnostics, not substitutes for the rational rank proof.

\subsection{Four-site positivity at every finite temperature}
For~\eqref{eq:q4}, $0<h<1$, $0\le b_4\le1/2$ and $0\le d_4\le1/5$. On $0\le\lambda\le1/3$,
\begin{equation}
 Q_-(\lambda)\ge\frac15-\frac16-\frac1{135}=\frac7{270}>0.
\end{equation}
On the rest of the interval put
\begin{equation}
 P(h,\lambda)=5(1+h^2)Q_-(\lambda),\qquad
 P(1,\lambda)=(2-\lambda)(\lambda-1)^2.
\end{equation}
Its derivative is
\begin{equation}
 \partial_hP=(1+2\lambda^2)(2h-\lambda)-3\lambda(4-\lambda^2)h^2.
\end{equation}
It is nonpositive for $h\le\lambda/2$. Otherwise, for $1/3\le\lambda\le1$ use $(2h-\lambda)/h^2\le1/\lambda$ and $1-10\lambda^2+3\lambda^4\le-2/27$. For $1\le\lambda\le2$ use $(2h-\lambda)/h^2\le2-\lambda$ and
\begin{equation}
 3\lambda(4-\lambda^2)-(1+2\lambda^2)(2-\lambda)
 =(2-\lambda)(\lambda^2+6\lambda-1)\ge0.
\end{equation}
Thus $P(h,\lambda)\ge P(1,\lambda)\ge0$. At the possible zeros $\lambda=1,2$, direct substitution gives strict positivity for $h<1$. Reflection proves positivity on negative energies, and $Q_+$ is positive for positive energies. The degree-three Fej\'er--Riesz factors therefore give four-site jumps. Direct substitution at $\lambda=1,2$ gives the required thermal ratios; positivity gives primitivity. No numerical root choice is needed for the existence theorem.

\subsection{Three-site linear exclusion on larger rings and the fifth-order law}
Every even $N\ge10$ has at least three distinct positive energies. A zero residual would require $b>0$ and agreement of an affine function with
\begin{equation}
 f(x)=\sqrt x\coth(z\sqrt x)
 =\frac1z+2z\sum_{n\ge1}\frac{x}{z^2x+\pi^2n^2},\qquad z=t/2,
\end{equation}
at three distinct $x=\lambda^2$. The partial-fraction identity is classical~\cite[Eq.~4.36.3]{dlmf}; every summand has strictly negative second derivative and the differentiated sums converge on compact positive intervals. Hence $f$ is strictly concave, precluding the affine fit. The case $b=0$ would make $1-2c+cx$ vanish at all these points, contrary to normalization. Compactness of~\eqref{eq:cone3} upgrades absence of a zero to a positive minimum.

For fixed $N$, choose $c=t^2/12+c_4t^4$ and $b=t/2-t^3/12+b_5t^5$. These lie in the interior of the physical cone for sufficiently small $t$. Expanding the residual in~\eqref{eq:three-opt} gives
\begin{equation}
 t^5\left[(b_5+c_4)\lambda-(c_4/2+1/144)\lambda^3-\lambda^5/1440\right]+O_N(t^7).
\end{equation}
The objective prefactor tends to $4/N$, yielding the upper bound in~\eqref{eq:fifth} after reparameterization. Conversely the $O_N(t^5)$ upper bound forces every residual on the fixed positive spectrum to have that order. Two distinct normalized residual equations first give $c=O(t^2)$, then $c=t^2/12+O(t^4)$ and $b=t/2-t^3/12+O(t^5)$. The scaled corrections are bounded; every convergent subsequence has limiting cost at least the regression minimum in~\eqref{eq:fifth}. The reverse bound follows by choosing a regression minimizer. A quadratic polynomial cannot be affine at three distinct $x$, so $\kappa_N>0$. For $N=10,12$, enumerating the intersections of two residual-zero lines and comparing all candidates algebraically gives the two stated constants. This is a fixed-size linear-class argument, not a uniform remainder or a nonlinear exclusion.

\section{Additional retained domains and robustness}\label{app:extensions}
The all-temperature size cutoff in Theorem~\ref{thm:nonlinear} does not supersede useful estimates at smaller sizes. In each row below, the bound is $\eta\ge g_ND+\delta_ND_{\NL}$ for unrestricted adjacent-pair noise; the same physical linear bath attains $g_N$. The native proofs and exact certificates are preserved under the indicated companion paths.
\begin{center}
\begin{tabular}{llll}\toprule
Size & Inverse-temperature domain & Certified penalty & Native support\\\midrule
$N=8,10$ & $0<t\le1/64$ & $t^3/40$ & DRE15\\
$N=12$ & $0<t\le1/64$ & $t^3/32$ & DRE16\\
Even $N\ge20$ & $0<t\le1/512$ & $t^3/8192$ & DRE16\\
Even $N\ge26$ & $0<t\le1/256$ & $t^3/1024$ & DRE17\\
Even $N\ge38$ & $0<t\le1/2$ & $t^3/1024$ & DRE18\\\bottomrule
\end{tabular}
\end{center}
For each of $N=8,10,12$, positive exact penalties are also certified at $t\in\{1/2,1,\log4,3/2,2\}$ in the corresponding DRE15/DRE16 temperature certificates. These are isolated accepted temperatures, not an interpolation theorem. The whole-temperature nonlinear classification is not asserted for every smaller even ring. In particular, failure of a particular energy-only dual ansatz is not evidence that nonlinear noise improves the optimum.

The cold heat argument has a volume-uniform quadratic perturbation version. Let $K'=K_0+E$ be a physical Hermitian imaginary-antisymmetric Majorana generator with $\norm E\le10^{-3}$, allowing disorder, pairing and nonlocal quadratic couplings. On every ring $N\ge6$ and for $t\ge3$, the actual linear minimum for this target satisfies
\begin{equation}
 \eta\ge g_{\lin}(K',t)D+
 (11t/32-1)(11t/32+2)D_{\NL}.
\end{equation}
The penalty is at least $97/1024$. To see the constants, the exact unperturbed certificate gives every local heat minimum at $t=3$ greater than $13/4$. Duhamel bounds the perturbation by $0.003e^{6.003}<0.003\cdot405$, leaving a floor greater than $407/200>65/32$. Convexity for each fixed local vector and each sign extends this to $a(t)\ge1+11t/32$ for $t\ge3$; apply~\eqref{eq:cold-general}. This is a one-body norm hypothesis. It is different from the fixed-six-site, arbitrary many-body perturbation bound~\eqref{eq:interacting}, and neither implies a Gibbs-state error estimate.

Separate retained results concern energy-residue fixed observables, near-conserving coherent controls and sharp support-dependent quartic inverse bounds. They address a different resource question from the noise objective. The short companion note \path{evidence/support/DEFERRED_FINDINGS.md} records the strongest endpoints, their prior-art relationships and the controls that prevent operational overinterpretation. No novelty scores or claims of external endorsement are used.

\section{Accepted formal scope and verification provenance}\label{app:verification}
The evidence has three distinct levels: analytic arguments, executable exact certificates with representation checks, and a supplied, explicitly partial Lean~4 formalization. None substitutes for the others. The claim-to-source map and native unchanged proof files in the companion identify the retained inputs for every theorem.

The accepted Lean endpoint includes the literal six-site, zero-chemical-potential target on all $64$ Fock states and all $4096$ Clifford labels. It proves that complete KMS symmetry forces the original centered adjacent-pair jumps to vanish for signed nonzero $\tau$, allowing odd, complex, inhomogeneous and mixed-grade noise and unrestricted coherent additions. Its formal quantitative chain covers the physical modular Gram/compound interfaces, normalized Choi/Schatten identity, grade pinching and local trace amplification.

More specifically, let $a_6$ be the actual minimum local heat-compression eigenvalue and let $g$ be the formal infimum over physical normalized linear baths. The accepted endpoint derives
\[
a_6-1\le g\le a_6+1,
\]
and, for $a_6>2$,
\[
\eta\ge gD+(a_6-2)(a_6+1)D_{\NL},
\]
including its near-optimal nonlinear-mass consequence and the sufficient six-site condition $|\tau|>\log12$. This $g$ is an actual infimum, not a premise that an optimum exists. Compact physical attainment and an optimizing bath were left open \emph{in the formalization}. The analytic construction~\eqref{eq:pair-jumps} does not retroactively close that formal endpoint.

The supplied accepted record contains $88$ compiler files ($87$ mathematical and one validation file), $886$ theorem/lemma declarations, and $625$ reported standard-axiom outputs for $606$ unique names. A historical zero-initial-reuse build passed all $88$ files. No new Lean build was performed for the original manuscript preparation or this independent editorial review. The package preserves all accepted sources and compact receipts; it is not the historical mathlib/build-cache environment or a clean-machine replay of that environment.

The general flat-band theorem, the explicit all-temperature values and attaining baths, the hot and middle uniform certificates, all-size and perturbed-target applications, and the three-/four-site results remain analytic or computer-assisted, not newly Lean-verified. In particular there is no formal claim of Gibbs-state accuracy, preparation complexity, mixing, an optimal diamond norm, or the full scope of Theorem~\ref{thm:nonlinear}.

The rational programs verify finite symbolic identities, complete interval covers, polynomial norm bounds, and finite-field ranks. Their arithmetic and physical interfaces have separate tests, but the programs are not themselves formal proof kernels. Floating-point Fourier/exterior and full-Fock tests are diagnostics, not acceptance of the universal inequalities. Current replays and historical receipts are stored separately; the README specifies which programs were actually rerun during preparation.

\paragraph{Archive navigation.}
In the editable ZIP, paths beginning with \texttt{DRE14/} or \texttt{DRE20/} resolve under \path{evidence/source_lineage/}. The claim and formal-scope maps are under \path{evidence/support/}. The accepted Lean sources and receipts are under \path{evidence/lean/accepted/}, and saved replay summaries are under \path{checks/} and \path{evidence/replay/}.

\clearpage
\bibliographystyle{unsrtnat}
\bibliography{references}
\end{document}